\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[left=25mm,right=25mm,top=24mm,bottom=24mm,headheight=15pt]{geometry}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{HTML}{184961}
\usepackage[colorlinks,allcolors=ink,pdfauthor={Atsuo Sadahiro},pdftitle={The upper spectrum of primitive sets with additive relations and no doublings}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\newcommand{\ph}{\varphi}

\begin{document}
\begin{center}
{\Large\bfseries\color{ink} The upper spectrum of primitive sets with\\[3pt] additive relations and no doublings\par}
\medskip
Atsuo Sadahiro\\[2pt]
{\small\href{https://orcid.org/0009-0007-0245-0426}{ORCID 0009-0007-0245-0426} $\cdot$ Version 2 $\cdot$ 27 December 2026}
\end{center}

\begin{abstract}
Let $t+1$ distinct positive integers have greatest common divisor one, contain no pair $x,2x$, and be determined up to scaling by their internal sums. We classify the sets whose largest element is at least $F_{t+1}$. For every $t\ge6$ their maxima are precisely $F_{t+1}+F_{t-s}$ for $6\le s\le t$ with $s\equiv0,4\pmod6$. Each value determines its set uniquely. The essential step concerns a set of order $t-1$ with two representations of its largest element. If the sum of its two largest elements reaches the threshold, a signed recurrence must close with a prescribed sign. A single deletion gives the required connectivity estimate. We also compute the exact Hausdorff distance from the normalized upper spectrum to its limit.
\end{abstract}

\section{The classification}
Write $F_0=0$, $F_1=1$ and $F_{j+2}=F_{j+1}+F_j$. Call a set $V$ of $t+1$ positive integers \emph{admissible of order $t$} if $\gcd V=1$, no $x,2x$ belong to $V$ together, and the rows $e_a+e_b-e_c$ for $a+b=c$ in $V$ span a space of dimension $t$ over $\mathbb Q$. The kernel is then spanned by the vector of values. A representation is an unordered pair of summands. Write $P(V)$ for the result of adjoining the sum of the two largest elements. Half this sum lies strictly between the two largest elements, so the new element cannot be twice an old one. The sum has a unique representation and increases the rank by one. Thus $P$ preserves admissibility.

\begin{thm}\label{main}
For $t\ge6$ the admissible sets with maximum at least $F_{t+1}$ are exactly
\[
 P^{t-s}(A_s),\qquad 6\le s\le t,\quad s\equiv0,4\pmod6,
\]
where
\[
 A_s=\{F_{s+1}\}\cup
 \{|F_{s+1-j}+(-1)^{j+1}F_j|:1\le j\le s\}.
\]
Their maxima are $F_{t+1}+F_{t-s}$, strictly decreasing in the indicated indices $s$.
\end{thm}

For $t=6q+r$, $0\le r<6$, there are $2q-1+\mathbf1_{\{r\ge4\}}$ such values by counting indices. The threshold itself occurs exactly when $t\equiv0,4\pmod6$. At order 18 the five values are
\[
4325,\quad4202,\quad4189,\quad4182,\quad4181.
\]
The missing index 14 has an arithmetic explanation. Every entry of $A_{14}$ is even.

\section{Context and construction}
Freitas, Friedland and Porta \cite{FFP} bound ratios of nonzero coordinates for a solution of a homogeneous system in terms of the row norms and number of variables. Here each additive row has $\ell^1$ norm three and primitivity fixes the scale. For this problem \cite{P1} gives $(\max V)^2\le F_{2t+1}$ in the absence of doublings. The exact largest and second largest values in \cite{P2,P3} correspond to $s=6,10$. The example of order twelve in \cite[Section 7]{P3} gives $A_{12}$. Our aim is to account for every subsequent index down to the threshold. We use the reductions of \cite{P2,P3} explicitly and give the changes to their local tests below.

\begin{lem}\label{seed}
For even $s\ge6$, $A_s$ is admissible exactly when $s\not\equiv2\pmod6$. In that case its three largest elements are $F_{s+1},F_s+1,F_s-1$.
\end{lem}
\begin{proof}
At $s=6$ we obtain $\{1,4,5,6,7,9,13\}$. At $s=8$ all entries are even. For $s=2n\ge10$, reflection of the indices pairs the terms other than the proposed maximum into
\[
 B_r^\pm=F_{n+1+r}\pm F_{n-r},\qquad 0\le r<n.
\]
Treat $F_{2n+1}$ as a singleton group at $r=n$. Divide by $F_{n-1}$ and put $z=F_n/F_{n-1}$. The first two ratios and the recurrence give $8/5\le z\le5/3$. The first five groups are affine in $z$. The table gives their values in increasing order at the endpoints, in units of one fifth and one third respectively. The last row counts entries strictly below twice the corresponding entry.
\begin{center}
\begin{tabular}{lrrrrrrrrrr}
\toprule
Group & $0-$&$1-$&$0+$&$1+$&$2-$&$2+$&$3-$&$3+$&$4-$&$4+$\\
\midrule
$z=8/5$, scaled by 5&5&16&21&26&31&37&53&57&88&90\\
$z=5/3$, scaled by 3&3&10&13&16&19&23&33&35&54&56\\
Count&1&5&6&6&8&8&10&10&10&10\\
\bottomrule
\end{tabular}
\end{center}
There is no equality with a double at either endpoint. All comparisons persist by affinity. For $r\ge3$ the relative deviation from the group center is at most $1/21$, since $F_{j+7}\ge21F_j$. Consecutive centers have ratios between $8/5$ and $5/3$. Hence consecutive groups are ordered with ratios at most $(5/3)(22/20)<2$. Groups two or more steps apart have ratios at least $(13/5)(20/22)>2$. This also separates groups $0,1,2$ from groups $5$ and above by comparison with group 3. The top three values follow.

The gcd divides $(F_s+1)-(F_s-1)=2$. Fibonacci parity has period three, so if $3\mid s+1$ the reflected terms have matching parity and all entries are even. Otherwise the maximum is odd. For the rank put $w_j=F_{s+1-j}+(-1)^{j+1}F_j$ and $m=F_{s+1}$. Then
\[
 w_1+w_2=m,\quad w_{j+1}=w_{j-1}-w_j\ (2\le j<s),\quad w_{s-1}-w_s=m.
\]
Fixing $m$ and changing $w_1$ by $\delta$ changes $w_j$ by $(-1)^{j+1}F_j\delta$. The last equation forces $\delta=0$. After changing column signs these equations are internal sums up to row signs. This also proves the rank assertion at $s=6$.
\end{proof}

The maxima at steps zero and one along the extensions of $A_s$ are $F_{s+1}$ and $F_{s+2}+1$. Addition gives the claimed formula. Distinct permitted indices differ by at least two, which yields strict ordering even at $F_1=F_2$.

\section{Reduction to a predecessor}
Write $L_n=F_{n+1}+F_{n-6}$ for the first maximum from \cite[Theorem 1]{P2}. We use the corrected proof in the second-version manuscript of \cite[Lemma 2]{P3}. If the maximum at order $n\ge6$ has two representations, it is at most $F_{n+1}$, with equality only at even $n$ and with set $A_n$. Indeed $F_{n+1}/\ph^n>5^{-1/4}$ at six and seven and hence thereafter by the recurrence. Thus equality meets the lemma's size hypothesis. The two signs agree as sets by reflection.

\begin{prop}\label{key}
Let $t\ge11$ and let $M>N$ be the two largest elements at order $t-1$. If $M$ has two representations and $M+N\ge F_{t+1}$, then $M=F_t$ and the set is $A_{t-1}$.
\end{prop}

\begin{proof}[Proof of Theorem \ref{main} assuming Proposition \ref{key}]
For a constructed family at order $n$ write $m>b>p$ for its top three elements. We have
\begin{equation}\label{gap}
 m+p<F_{n+2},\qquad 2m+p<F_{n+3}.
\end{equation}
At the seed both gaps are one. For the extension at $n=7$ use $m=22,p=9$. For an extension at $n\ge8$ we have $p\le L_{n-2}$. Indeed, after at least two steps $p$ was the maximum two steps earlier. After just one step $n\ge11$ and $p=F_{n-1}+1$. Now replace $m,p$ by $L_n,L_{n-2}$ in \eqref{gap} and check $n=8,9$, then add.

At orders six through ten the second values are $11,20,33,53,89$ by \cite[Section 3]{P3}. Only the last reaches the threshold, with unique set $A_{10}$. The first values have unique sets by \cite{P2}. For $t\ge11$ a multiply represented maximum is already settled. Otherwise delete the maximum. Its column occurs once and its recovery as a sum preserves the gcd, so the predecessor is admissible. We have $M+N\ge F_{t+1}$.

If $M\ge F_t$, induction classifies the predecessor and the first inequality of \eqref{gap} forces its top pair. If $M<F_t$, Proposition \ref{key} permits deletion of $M$ as well. The resulting maximum $N$ exceeds $F_{t-1}$, so induction applies. Its top pair would give at least $F_t$ by construction. Hence $M\le N+p$ where $p$ is now the third element from the top at order $t-2$. The second inequality gives $M+N\le2N+p<F_{t+1}$, a contradiction.
\end{proof}

\section{Connectivity at the lower threshold}
We prove Proposition \ref{key} in the remaining sections. Write $\ph=(1+\sqrt5)/2$ and $c=52359/100000$. The comparisons at $t=11,12$ and addition give $F_{t+1}^2>c\ph^{2t}$. The choice matters since $144^2/\ph^{22}<0.5236$.

Take an additive basis containing the two representations of $M$ and append $S=M+N$, using labels also for coordinate vectors. By primitivity the absolute determinant is a positive integer multiple of $M+N$. Every column must occur twice or more in the additive basis. A column other than $M$ occurring once would permit deletion and recovery by a sum or difference, giving $M+N<2L_{t-2}<F_{t+1}$. A missing column contradicts the one-dimensional positive kernel.

\paragraph{Correction and strategy.}
For a path of $r$ rows the normalized squared determinant factor is $F_{r+1}^2/\ph^{2r}$. The upper bound $9/\ph^6$ used in version 1 for a sole path is not a general bound for $r\ge3$. The maximum in this range is $25/\ph^8$ at four, as noted in \cite[Sec.~3]{P5} and \cite[Sec.~3]{P6}. This exceeds $c$. Instead of charging a factor to the entire matrix, we keep the two largest labels and bound their sum after a single deletion. This proof uses only the first reduction of \cite[Sec.~2]{P2} and its first-maximum theorem with the path correction. The classification in Theorem~\ref{main} is unchanged.

Let $H_k$ denote the Gram determinant of $k$ independent rows, and call $H_k/\ph^{2k}$ their cost. Join rows with nonzero inner product, calling the components colors. We will use
\[
 L_j\le \lambda_0\ph^j,\qquad \lambda_0=22/\ph^7,\qquad j\ge6.
\]
Indeed $L_6=13$, $L_7=22$, and $L_j/\ph^j$ obeys a convex recurrence with weights $\ph^{-1},\ph^{-2}$.

\paragraph{A deletion estimate.}
Suppose $r$ lower columns, avoiding $M,N$, are used by just $r$ additive basis rows, possibly after an integral row operation preserving the additive form of the surviving rows. Let $\Delta$ be the absolute determinant on the removed columns, assumed positive. The remaining $t-r$ values have $t-r-1$ independent additive rows. Their gcd $g$ divides $\Delta$, since multiplication by the block adjugate gives $g\mid\Delta v$ for every original value $v$, and the original values are primitive. After division by $g$ the set is admissible and contains at least two values, hence at least seven by the small cases of \cite{P2}. Adjoin its top sum. The result has order $t-r$ and maximum $(M+N)/g$. Thus
\begin{equation}\label{deletion}
 \frac{(M+N)^2}{\ph^{2t}}
 \le \frac{\Delta^2 L_{t-r}^2}{\ph^{2t}}
 \le \lambda_0^2\frac{\Delta^2}{\ph^{2r}}.
\end{equation}
This is an estimate on the values. No equality between $M+N$ and the absolute determinant is needed.

\paragraph{Connectivity.}
All rows using $M$ or $N$ have the color of $S$. Those using just one meet $S$ directly. The only possible row using both is $N+(M-N)-M$, in coordinate notation. It meets the other chosen representation of $M$ in the $M$ column alone. If the Gram graph were disconnected, two colors would share a column. Otherwise, after permutations, the nonsingular matrix would split into square blocks, and a block avoiding $S$ would annihilate a positive vector. Every column shared between colors is therefore a lower column.

As in \cite[Sec.~2]{P2}, form the graph joining different-colored rows sharing a column. Such rows share a cancelling pair. The first nontrivial component is a path or a three-leaf star. The row $S$ is isolated in this graph. We spell out the deletion in either case.
\begin{itemize}
\item For a path of $r\ge2$ rows, the shared pairs use $r$ columns touched by no other row. On these columns the block is tridiagonal with diagonal one after row sign changes and opposite off-diagonal products $-1$. Thus $\Delta=F_{r+1}$. For $f_r=F_{r+1}/\ph^r$ the same convex recurrence and $f_3<f_4<f_2$ give $f_r^2\le4/\ph^4$ for all $r\ge2$ and $f_r^2\le25/\ph^8$ for $r\ge3$.
\item For a star, orient the center as $(1,1,1)$ on its three columns by column signs, and orient the leaves as the cyclic differences. No other row uses these columns. The three outside labels are distinct, since the center and any two leaves together use at least five labels. Replace one leaf by the sum of the oriented leaves. The center columns cancel. The surviving triple annihilates the positive values and is therefore additive up to sign. Delete the center and the other two leaves, giving $r=3$ and $\Delta=3$.
\end{itemize}
In either case \eqref{deletion} yields
\[
 \frac{(M+N)^2}{\ph^{2t}}\le\frac{4\lambda_0^2}{\ph^4}
 =\frac{1936}{\ph^{18}}<0.335065<c,
\]
a contradiction. In particular there is no need to bound an exhaustive path by a cost below $c$. Such a path cannot use all columns because both top labels survive.

The Gram graph is connected. A connected extension containing $S$ cannot increase cost, by the inverse diagonal estimate in \cite[Sec.~2]{P2}. More explicitly, at size $j$ the inverse diagonal for the last row is at least $F_{2j-1}/F_{2j+1}>\ph^{-2}$, and its reciprocal is the determinant multiplier. Since the full absolute determinant is at least $M+N$, every connected subfamily containing $S$ satisfies $H_k>c\ph^{2k}$.

\section{Rechecking the initial rows}
We adapt the structural arguments of \cite[Sections 4--5]{P3} with the changes below. We detail the numerical dependencies because the original proposition there assumes a higher threshold. For $k=4,\ldots,9$ the new integer minima are
\[
 25,\quad65,\quad169,\quad442,\quad1156,\quad3026.
\]
For a new long row with inner products $w$ against a family of Gram matrix $G$, the multiplier is $3-w^TG^{-1}w$. A contact means a nonzero entry of $w$. Two contacts give multiplier at most $5/2$, improved to $7/3$ if the two rows are orthogonal, by projection onto their signed sum.

Whenever our prescribed independent additive rows include two representations of $M$, we may extend them to a basis and apply Section~4 anew. When $d$ is found we choose the basis anew to include $D,X$ and retain this pair thereafter. Positive Gram determinants certify independence. Two distinct additive rows have inner product of magnitude at most one, since a shared pair with fixed relative signs determines the third label. Joint multipliers are bounded above by the product of the individual ones by orthogonal projection.

\paragraph{Local test convention.}
We identify labels with unit vectors. To test a restriction to old columns, enumerate entries $0,\pm1$ with support size one to three. Before changing column signs allow at most two positive entries and one negative entry, orienting the row as a sum minus its result. Unused entries lie in fresh columns. Compute the inner product column $w$ and discard entries of magnitude above one. For a test involving only contacts, enumerate $w$ directly over $\{0,\pm1\}^k$, fixing the sign of one contact. Retain zero contact columns separately. For nonzero $w$ keep the row only if
\[
 \det\begin{pmatrix}G&w\\ w^T&3\end{pmatrix}>c\ph^{2k+2}.
\]
At $H_6=169$ two contacts fail since $169(5/2)<442$. Thus one need only try six unit columns to check for a connected extension. Such an extension is necessary since $t\ge11$.

\paragraph{The four initial rows.}
Put $d=M-N$. In its absence $N$ can occur only as a result and has two representations. Two representations each of $M,N$ together with $S$ give $H_5=54,60$ or $64$ by the sixteen cross-overlap patterns of \cite[Section 4]{P2}. Thus $d$ occurs. Choose $D=N+d-M$, a second representation $X=x+y-M$ and a row $Y=u+v-N$ since $N$ must occur again. Then $d<x,y<N$. In order $S,D,X,Y$ the Gram matrix is
\[
 G=\begin{pmatrix}2&0&-1&-1\\0&3&1&h\\-1&1&3&j\\-1&h&j&3\end{pmatrix}.
\]
If $Y$ uses $d$, then $h=j=0$ since a common summand with $X$ would leave $2d$ as the other summand of $X$. Otherwise $h=-1$ and $j=0,1$. The case $j=1$ gives 24. The remaining determinants are 28 for $h=-1$ and 31 for $h=0$.

The four-entry test allows a further contact with $S$ only at 31 and then only with zero contact at $D$. At 31 any additional representation of $M$ or $N$ avoids $d$ and meets $D$. Here one may fix a basis containing $D,X,Y$ and test all its remaining rows. Thus no further row uses either top label. Some further row must meet $X$, for otherwise the only further use of $x,y$ would be a single difference relation. Deleting these two columns with $X$ and the difference row gives $r=2$, $\Delta=2$ in \eqref{deletion}, a contradiction. The same applies to $Y$ at 28.

\paragraph{Two rank facts.}
After deleting the first four rows and the two top columns, the remaining rows have a two-dimensional kernel containing a positive vector. Hence there cannot be three mutually orthogonal nonzero nonnegative vectors such that each Gram component meets at most one of them. Indeed projection onto the kernel preserves their pairwise orthogonality, since the complementary projection is the sum of the mutually orthogonal component projections. All three kernel projections have positive inner product with the positive vector. This is the separation argument of \cite[Section 4]{P3}.

Also, if $k$ selected rows including $S$ occupy $k+1$ columns and $l>0$ columns remain, the $l+1$ remaining rows must have restriction rank at least two on the old columns. Otherwise independence requires the new block to have column rank $l$ and column space disjoint from that of the old restriction. The positive value vector annihilated by these remaining rows contradicts this, as in \cite[Lemma 4]{P2}.

\paragraph{The case 28.}
Contacts are required with $D,X,Y$. Two double contacts give at most $67^2/28<169$. A double contact and the missing single contact give at most 169. Indeed, up to exchanging $X,Y$ and signs their columns are $(0,1,1,0)$ and $(0,0,0,1)$ in the order above. For the displayed columns the three mutual products $-1,0,1$ give $131,169,151$. At 169 the next single contact gives at most 440 and two contacts give at most $169(5/2)<442$. Thus three single contacts are necessary. Testing their $3^3$ mutual products leaves only the orthogonal triple with determinant 460. Since $460(5/2)<1156$ and reattachment to the first four gives at most 1140, each further connected extension attaches by a single edge outside the first four. Indeed connected cost is nonincreasing, and any direct contact with the first four could have been tested immediately after the triple. Removing the first four leaves three trees, separating $e_d,e_x+e_y,e_u+e_v$, a contradiction.

\paragraph{The case 31.}
Write $Y=d+a-N$ and $b=|a-d|$. The deletion bounds $4L_{t-3},6L_{t-4}<F_{t+1}$ start at $t=11,12$ and propagate by addition. The bound $14L_{t-6}<F_{t+1}$ starts at $13,14$ since that deletion leaves at least seven elements.
If no further row uses $d$, delete $N,d$ and $D,Y$. The remaining gcd divides two by $M-a=2d$ and primitivity, so $M+N<4L_{t-3}$, impossible. In this and subsequent deletions the retained rows are independent, vanish on the deleted columns, and number one less than the retained values. Division by their gcd therefore gives an admissible set.

Suppose $b$ is absent. An extra row using $d$ avoids $a$. Testing restrictions on $(M,N,d,a,x,y)$ with the first two entries zero leaves the contact column $(0,1,0,1)$ up to sign, giving 70. A row meeting $X$ then gives either 176 or 169, with contact column $(0,0,1,0,0)$ or $(0,1,1,0,0)$. At 169 no unit extension reaches 442. At 176 multiple contacts are excluded thereafter by $176(5/2)<442$. Thus $d$ cannot recur, and any further use of $a$ or contact with $e_x+e_y$ starts a separate branch at $Y$ or $X$. No branches can merge. This separates $e_d,e_a,e_x+e_y$, a contradiction.

Consequently $b$ occurs. It differs from $a,d$ by the doubling prohibition. Put $\epsilon=\operatorname{sign}(a-d)$ and $Z=d-a+\epsilon b$. The next two arguments adapt \cite[Section 5]{P3}. The first five rows are always ordered $S,D,X,Y,Z$.

\subsection{When the difference is a summand}
We have $b>d$, $a>2d$ and $X=b+w-M$ with $w$ the label of value $3d$. Here $H_5=76$. The restriction test gives
\[
\begin{array}{c|rrrrr}
 &b&w&b-w&a+b-w&d-b+w\\\hline
 H_6&177&188&197&196&169 .
\end{array}
\]
The last has no surviving unit extension. The preceding one forces $a=2d$. The two single types cannot coexist since $177\cdot188<442\cdot76$. Hence the rank fact requires a pair row and a single row. For mutual products $-1,0,1$ their determinants are $335,453,419$ with $b$, and $430,486,390$ with $w$. They are orthogonal. The single must share the pair's fresh column and introduce one further column.

Since $486(7/3)<1156$, no subsequent connected extension can meet two orthogonal rows. The pair is unique. Any other single meets $X$ and must be orthogonal to the pair, itself orthogonal to $X$. This fixes the shared fresh column and relative sign, reproducing the same single. Only the two new labels remain accessible. Using the shared one alone meets both rows. Using both meets the pair and requires orthogonality to the single. Using the other alone meets the single. Again rank requires both a pair and a single, mutually orthogonal because the new pair is orthogonal to the preceding single. This repeats with two fresh labels. If all columns are used, a further triple cannot fit on two accessible labels. Thus no finite completion exists.

\subsection{When the difference is a separate label}
Here $H_5=81$. We show that subsequent rows avoid $d$ and have coefficient at $b$ equal to $\epsilon$ times that at $a$ whenever they use $a$. Test restrictions on $(d,a,x,y,b)$ for both signs. The only survivor using both $d,a$ is $-\epsilon d+\epsilon a+b$, of value $2b$. Other violations $F$ are orthogonal to $X$. Test a required contact $R$ with $X$ by fixing $w_S=0,w_X=1$ and enumerating the remaining four entries. The last column lists the possible unit extensions.
\begin{center}
\begin{tabular}{rllc}
\toprule
$H_6$ & Contacts of $F$ up to sign & $H_7$ with $R$ & Next contact\\\midrule
170 & all violations at 170 & none & ---\\
179 & $(0,1,0,1,0)$ &448& $Z,R$\\
180 & $(0,0,0,1,-1)$ &451& $R$\\\bottomrule
\end{tabular}
\end{center}
In both surviving cases $R$ has contact column $(0,0,1,0,0,0)$ and avoids $d,a,b$. Multiple contacts are excluded by $451(5/2)<1156$. Any later row meeting these seven could be tested directly against them, so later rows avoid $d,a$ by orthogonality to $D,Y$. At 451, $F$ avoids $b$ and no later row meets $Z$, leaving $b$ used only once.

At 448 write $u=\epsilon b$, using signed coordinate vectors with signs matching the signed values. Then $F=d-u-z$ with fresh signed label $z$. The contact column $(0,1,0,1,0)$ and the restriction test fix these signs. Orthogonality to $F$ forces $R$ to avoid $z$. The necessary second use of $z$ must be orthogonal to $F$, giving $T=u-z-e$ with a fresh signed label $e$. Indeed a third label $x$ or $y$ would meet $X$ as well as $Z$. The relative signs fix this row uniquely, and neither $u$ nor $z$ can recur alone because that would meet $F$.

Delete $M,N,d,a,|u|,|z|$ and $D,X,Y,Z,F,T$. The remaining $m=t-6$ values have gcd $g$, with $m\ge7$ by the small-order exclusion in \cite{P2}. Since $M=x+y=3d+u$ and $e=2u-d$, we have $2M=7d+e$. Thus $g\mid7d$ and substitution gives $g\mid7$ by primitivity. After division, appending the largest pair sum yields $M\le gL_m$. This contradicts $M+N<14L_m<F_{m+7}$, starting with $308<377$ and $490<610$. The claimed restriction follows.

Write $u=a-d$. If no further row uses $a$, delete $M,N,d,a$ and $D,X,Y,Z$. Now $M=3a-2u$ gives $g\mid3$ by the same argument, contradicting $M+N<6L_{t-4}<F_{t+1}$. A further row using $a$ must therefore use $u$ with matching signed coefficient. Its third label has absolute value $|2a-d|$. If this is $x$ after exchange, $x>d$ forces $a>d$ and $2a-d=x$. The six rows give 185. The only nonzero restrictions on $x,y,b$ up to sign are $x-y,x-y+b,y$, giving $474,484,451$. The first two have mutual product two. The first and third give at most $474\cdot451/185<1156$. The second and third have mutual product $-1$ and give 968. Restriction rank at most one is impossible since $t>7$. Thus the third label is fresh and $H_6=209$.

\section{The last two coordinates}
We now have signed labels $u_0=a$, $u_1=a-d$, $u_2=2a-d$. In addition to $S,D,X,Y$ take
\[
 T_1=a-d-u_1,\qquad T_j=u_{j-2}+u_{j-1}-u_j\quad(2\le j\le i).
\]
At $i=2$ and after each forced continuation, only $x,y,U=u_{i-1},V'=u_i$ remain accessible among the $k+2$ columns, where $k=i+4$. 
\paragraph{Why $U$ must recur.}
If $U$ does not recur, remove all old columns except $x,y,V'$ and all selected additive rows. Both removed counts equal $r=i+3$. The remaining $m=t-r$ values have gcd $g$ and $m\ge7$ by the small-order exclusion. Back substitution gives
\[
 M=(-1)^{i+1}(F_rU-F_{r-1}V').
\]
This follows from $M=3a-2u_1$ at $i=1$ by reversing the recurrence. Since $g$ divides $M=x+y$ and $V'$, it divides $F_rU$. Reversing the recurrence expresses every deleted value as an integer combination of $U,V'$, so $g\mid F_r$. Appending the largest pair sum after division gives $M\le gL_m$. The normalized sequences $F_r/\ph^r,L_m/\ph^m$ satisfy a convex averaging recurrence. Starting at $r=5,6$ and $m=7,8$ gives
\[
 (M+N)/\ph^t<2(F_r/\ph^r)(L_m/\ph^m)\le220/\ph^{12}<\sqrt c,
\]
a contradiction.

\paragraph{Projection.}
The homogeneous equations including $S$ have kernel coordinates
\[
 M=m,\ N=-m,\ d=2m,\ a=-3m,\ u_j=-F_{j+4}m,\quad
 x=m/2+h,\ y=m/2-h .
\]
The coefficient vectors are orthogonal with squared norms $F_kF_{k+1}+1/2$ and 2 by the sum of Fibonacci squares. Deleting $M,x$ gives a unit minor by substitution. Reducing it to the identity gives a matrix $[I,B_0]$ up to column order. Its Gram determinant equals $\det(I+B_0^TB_0)$, the kernel Gram determinant for free variables $M,x$. Changing to $m,h$ has determinant one, so $H_k=2F_kF_{k+1}+1$. A row with $\ell$ new entries evaluating on the old kernel to $\alpha m+\beta h$ has multiplier
\[
 \ell+\beta^2/2+2\alpha^2/H_k.
\]
Orient the next row $B$ at $U$ with coefficient one. A negative coefficient at $V'$ gives inner product two with $T_i$. A positive one gives a fresh continuation or $x=\sigma(U+V')$ after exchange, $\sigma=\pm1$. Otherwise the possibilities are $U$, $U\pm(x-y)$ and $U\pm x,U\pm y$. Equal signs on $x,y$ would meet $X$ with magnitude two. Call the first two types single. Their inner products with the old rows agree. A fresh continuation fixes its third label uniquely, so once the alternatives are eliminated all remaining rows avoid $U$.

\subsection{Short chains}
For $2\le i\le8$ the only possibilities are continuation, a single row, or the identification with $\sigma=1$. For a single row, a separate row $R$ must meet $X$. Only the restriction $x$ or $y$ up to sign with $\langle R,B\rangle=0$ survives. Now $V'$ occurs only in $T_i$. Its necessary reuse meets $T_{i-1}$ if it uses $U$, and $T_i$ otherwise. This row can be tested immediately even if other rows also attach to $R$.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$i$ & After $B,R$ & $T_{i-1}$ alone & $T_i$ alone & After identification and next row\\
\midrule
2&1171&2988&2982&1198, 1225\\
3&3056&7778&7802&3047, 3136\\
4&7991&20398&20392&8100\\
5&20911&53358&53382&21025\\
6&54736&139728&139722&54756\\
7&143291&365768&365792&142884\\
8&375131&957628&957622&373321\\
\bottomrule
\end{tabular}
\end{center}
Both middle columns fall below the required minimum, as does $5/2$ times the second column. After identification the only nonzero restrictions are $x-y+V'$ and, for $i=2,3$, $x-y$. They cannot coexist by their mutual product two. The old restriction rank is at most one, so the second rank fact in Section 5 excludes fresh columns. Thus $t=k+2$, and the last row is $x-y+V'$.

To reproduce the table take every nonzero vector in $\{0,\pm1\}^4$ of support at most three on $(x,y,U,V')$. Discard inner products of magnitude above one. Border the Gram matrix with the resulting column and diagonal three, retaining every zero contact column or determinant above the cutoff. For $R$ test all three mutual products with $B$. For the middle columns border by a unit vector. For the last column first adjoin $x-U-V'$ and repeat the four-coordinate test. With $z=H_k/c>1$, the cutoff is equivalent to $z^2-(F_{2k-1}+F_{2k+1})z+1>0$.

\subsection{Long chains}
For $k\ge13$ put $\rho=1.619+1/233+1/(4\cdot233\cdot377)$. We have $1.617<F_{k+1}/F_k<1.619$ by addition. The kernel formula bounds the multiplier for $U\pm x,U\pm y$ by $7/4$, since $(0.619+1/466)^2/1.617<1/4$. As $H_{13}=175683$ and cost cannot increase, $175683(7/4)/\ph^{28}<c$ excludes these rows.

For a single row $B$ the new determinant is $2(F_{2k+1}+1)$, whose cost decreases by Binet's formula. The determinant at $k=13$ is 392838. A row $R$ meeting $X$ uses one of $x,y$. If it also uses one of $U,V'$, its multiplier relative to the original family is at most $1.5+(1+1/466)^2/1.617<2.2$. With both, it is at most $1/2+\rho<2.2$. The joint multiplier is bounded by the product, and $392838(2.2)/\ph^{30}<c$.

Otherwise the multiplier for $R$ is at most $5/2+1/(2H_k)<2.501$. Again reuse of $V'$ requires contact with $T_i$ or $T_{i-1}$. Each has two orthogonal neighbors, namely $B$ and respectively $T_{i-2}$ or $T_{i-3}$. Projection onto these neighbors has squared length at least $2/3$. The inverse diagonal is therefore at least $3/7$, giving a single-contact multiplier at most $18/7$. Multiple contacts give at most $5/2$. This contradicts
\[
 392838(2.501)(18/7)/\ph^{32}<c.
\]

\section{Closing the recurrence}
A finite set cannot continue indefinitely. For a long chain the remaining case is $J=x-\sigma(U+V')$. Its multiplier is at most $1/2+\rho$ by the kernel formula. It meets $X,T_{i-1}$ only. Now $T_i$ is the only vertex of degree one. Indeed $T_1,T_2$ attach to $D,Y$ respectively and $T_j$ attaches to $T_{j-2}$ for $j\ge3$.

A vertex with two neighbors has inverse diagonal at least $2/5$, since projection onto their signed sum has squared length at least $4/8$. Thus a single contact there gives multiplier at most $2.6$. Multiple contacts also fail since
\[
 175683(1/2+\rho)(2.6)/\ph^{30}<c.
\]
Every further row must therefore be orthogonal to $X,T_{i-1},J$. On the four accessible columns its coefficients $(b_1,b_2,b_3,b_4)$ satisfy
\[
 b_1+b_2=0,\quad b_3=0,\quad b_1-\sigma(b_3+b_4)=0 .
\]
Up to sign the only nonzero restriction is $K=x-y+\sigma V'$. With $k+1$ rows on $k+2$ columns the same rank observation excludes fresh columns. Indeed if there were $l>0$ new columns, the remaining $l+1$ rows would require an independent new block with image disjoint from the old contribution of rank at most one. Their positive value vector contradicts this. Hence $t=k+2$ and the last row is $K$.

For both chain lengths, on the two kernel coordinates $J,K$ give
\[
 \begin{pmatrix}1/2+\sigma F_{k+1}&1\\-\sigma F_k&2\end{pmatrix}.
\]
Deleting the columns $M,x$ in the first $k$ rows leaves a unit minor by successive substitution. The coordinate change from $M,x$ to $m,h$ has determinant one. Thus the full absolute determinant is $|1+\sigma F_{k+3}|$. It is a positive multiple of $M+N\ge F_{t+1}$, forcing $\sigma=1$ and $M+N=F_{t+1}+1$.

Now $x=u_{i+1}$, $y=u_{i+2}$ and $M=u_{i+3}$. Since $u_j=F_{j+1}a-F_jd$ and $M=a+2d$, we obtain
\[
 (a,d)=\lambda(F_{k-1}+2,F_k-1),\qquad
 M+N=2a+3d=\lambda(F_{k+3}+1).
\]
Hence $\lambda=1$ and $M=F_t$. The multiple-representation result from \cite{P3} identifies the predecessor with $A_{t-1}$. This proves Proposition \ref{key} and completes the classification. \hfill$\square$

\clearpage
\appendix
\section{Verification of the boundary cases}
The relaxed local test of \cite{P3} used a lower bound of 170 at size six. At the present threshold 169 survives. This appendix records enough information to check the four borderline matrices without constructing sets.

Let $G_h$ be the four-row matrix of Section 5 with $j=0$. Write $G[w]$ for bordering $G$ with column $w$, its transpose and diagonal entry three. Each row of the table specifies $B=G_h[w][v]$ with $\det B=169$. The last column gives the six values of $\det B[e_i]$ in order.
\begin{center}
\small
\begin{tabular}{rlll}
\toprule
$h$ & $w$ & $v$ & Unit extensions\\\midrule
$-1$ & $(0,1,1,0)$ & $(0,0,0,1,0)$ & $371,427,421,411,436,440$\\
$-1$ & $(0,1,0,-1)$ & $(0,0,1,0,0)$ & $371,427,411,421,436,440$\\
$0$ & $(0,1,0,1)$ & $(0,1,1,0,0)$ & $371,427,418,424,431,437$\\
$0$ & $(0,1,1,0)$ & $(0,1,0,1,0)$ & $371,427,418,424,437,431$\\
\bottomrule
\end{tabular}
\end{center}
In the last row the fifth relation is $Z=d-a+b$ and the sixth restricts to $d-b+w$ in the notation of Section 5.1. The contributions at $d$ and $b$ cancel, giving $(d-a+b)\cdot(d-b+w)=1-1=0$.

One can compute the last column by $3\det B-\det B_{\widehat i,\widehat i}$, deleting row and column $i$ in the minor. The largest entry is 440. For a multiple contact the upper bound is $169(5/2)$, also below 442. Thus all four cases terminate before the required size. The accompanying program checks these entries by expansion along successive rows, independently of the elimination used for the local searches.

\paragraph{Dependencies.}
The classification uses the first maximum and the determinant reductions of \cite{P2}, as well as the small-order values and the multiple-representation lemma of \cite{P3}. The predecessor assertion for the higher threshold in \cite{P3} is not assumed here. Sections 5 and 6 adapt its case analysis, including the rank and separation arguments, with the new cutoff throughout.

\paragraph{Scope and verification.}
This theorem concerns the range starting at $F_{t+1}$. For subsequent results below that threshold see \cite{P5,P6}. The local determinant tests have fixed size independent of $t$. Supplementary checks evaluate the signed closing determinants for $2\le i\le100$ and the two inequalities in \eqref{gap} on 3,553 constructed sets through order 150. These finite ranges are not assumptions of the induction.

\paragraph{Checking the revision.}
The accompanying \texttt{revision.py} checks the constants in Section~4 with rational enclosures. The two local runs at $0.52359$ and $0.5236$ agree on the recorded cases. Only the former is used as a global lower bound: at $t=11$ the normalized square lies strictly between these two numbers. The proof uses the multiple-representation lemma and small orders from \cite{P3}, with the path correction in \cite{P5}. It does not invoke the connectivity estimate of \cite{P3} at the present threshold.

\clearpage
\section{Exact distance to the limiting upper spectrum}
Here is a consequence of Theorem~\ref{main} that quantifies the effect of the missing indices. Let $I=\{s\ge6:s\equiv0,4\pmod6\}$. Let $U_t$ consist of the attainable maxima at order $t$ divided by $F_{t+1}$, retaining only ratios at least one. Define
\[
 U_\infty=\{1\}\cup\{1+\ph^{-s-1}:s\in I\}.
\]
For compact subsets of the line, the Hausdorff distance $d_H$ is the larger of the two directed distances, each the supremum of distances from points of one set to the other. For $t\ge6$ the exact distance is
\[
 d_H(U_t,U_\infty)=
 \begin{cases}
 \ph^{-t-1}, &t\equiv0,4\pmod6,\\
 1/F_{t+1}, &t\equiv1,2,5\pmod6,\\
 2/F_{t+1}, &t\equiv3\pmod6.
 \end{cases}
\]
\begin{proof}
Subtract one and multiply both sets by $F_{t+1}$. The finite offsets are $F_{t-s}$ for $s\in I$, $s\le t$. For each such index the matched error is
\[
 |F_{t-s}-F_{t+1}\ph^{-s-1}|=F_{s+1}\ph^{-t-1}
 \le F_{t+1}\ph^{-t-1}<1/2,
\]
by Binet's formula (the last bound follows from $(1+\ph^{-14})/\sqrt5<1/2$). Let $j=t-\max(I\cap[6,t])$. In residue order $0,1,2,3,4,5$, the gaps $j$ are $0,1,2,3,0,1$.

If $j>0$, the offset zero in the limit has distance $F_j$ from the finite offsets. Every omitted index gives an offset between zero and $1/2$, hence within $F_j$ of the smallest finite offset. Together with the matched bounds this proves equality. If $j=0$, zero belongs to both sets. The limit offset for $s=t$ is strictly below $1/2$, so its nearest finite offset is zero, and its distance is the largest matched error. Omitted offsets are smaller. Undoing the scaling proves the formula.
\end{proof}

In particular $2/F_{t+1}$ is a sharp uniform upper bound, attained for every $t\equiv3\pmod6$. The only accumulation point of $U_\infty$ is one. This conclusion concerns the truncated spectrum and does not determine accumulation from below one.

\paragraph{Disclosure.}
OpenAI's ChatGPT generated the mathematical arguments, manuscript and verification programs under the author's direction. The checks are internal and do not constitute peer review or formal verification.

\end{document}